\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=21.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}

\usepackage{esint,bm,mathrsfs}

\title[Critical Growth in Orthonormal Strichartz Estimates]{Critical Growth in Orthonormal Strichartz Estimates on the Line}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Critical Growth in Orthonormal Strichartz Estimates on the Line},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
For the one-dimensional free Schr\"odinger density estimate in $L^2_tL^\infty_x$ we prove that the best $\ell^\beta$ constant grows as $(2-\beta)^{-1/2}$ as $\beta\uparrow2$. At $\beta=2$ the best constant for systems of length $N$ has order $\sqrt{\log(1+N)}$.
\end{abstract}
\maketitle
\section{Introduction}

Let $U(t)=\exp(it\partial_x^2)$ on the line. Write $C_{\beta,N}$ for the least constant such that every orthonormal family $f_1,\ldots,f_N$ in $L^2(\R)$ satisfies
\begin{equation}\label{ineq}
 \left\|\sum_{j=1}^N\lambda_j|U(t)f_j|^2\right\|_{L^2(\R_t;L^\infty(\R_x))}
 \le C_{\beta,N}\|\lambda\|_{\ell^\beta}.
\end{equation}
Here the mixed norm uses the essential supremum in space at each time. Set $C_\beta=\sup_N C_{\beta,N}$.

The orthonormal problem was discussed by Frank and Sabin \cite{FS}. Bez, Lee and Nakamura \cite[Theorem 1.4 and Section 3]{BLN} established the weak time estimate throughout the strict range, showed failure at the endpoint and discussed the strong estimate through $\beta=4/3$. Gong, Hadama and Toyoshima \cite[Theorem 1.2]{GHT} proved the remaining strong range. We take this exponent classification as known and ask for the dependence on the distance to the endpoint and on the number of functions.

\begin{theorem}\label{main}
Uniformly for $N\ge1$ and $3/2\le\beta\le2$,
\[
 C_{\beta,N}\asymp \min\{\sqrt{\log(1+N)},(2-\beta)^{-1/2}\},
\]
where the second entry is infinite at $2$. In particular $C_\beta\asymp(2-\beta)^{-1/2}$ as $\beta\uparrow2$.
\end{theorem}
For $1\le\beta\le3/2$ the constants satisfy $C_{\beta,N}\asymp1$ uniformly in $N$ and $\beta$. Indeed $\|\lambda\|_{\ell^{3/2}}\le\|\lambda\|_{\ell^\beta}$ implies $C_{\beta,N}\le C_{3/2,N}$, which is bounded by the theorem. For the reverse bound choose one fixed normalized Schwartz function with nonzero value at the origin, complete it to an orthonormal family of length $N$ and use $\lambda=(1,0,\ldots,0)$. Continuity of its evolution near $(0,0)$ gives a fixed positive lower bound for the left side of \eqref{ineq}.

The lower examples use intervals of equal length in the energy variable $\xi^2$. For the upper bound we divide the time line into intervals of equal mass for a measure determined by the test function. Interactions across a cut then satisfy a Hilbert--Schmidt estimate independent of the lengths of the intervals.

\section{A bound for the first singular values}
Let $W\ge0$ on $\R^2$, $w(t)=\int_\R W(t,x)^2\,dx$ and $w\in L^2(\R)$. Suppose an integral kernel satisfies
\begin{equation}\label{kernel}
 |A(t,x;s,y)|\le D\,W(t,x)|t-s|^{-1/2}W(s,y)
\end{equation}
almost everywhere, and let $A$ be the operator defined by this kernel form. Write $s_n$ for singular values in decreasing order.
\begin{lemma}\label{prefix}
The operator $A$ is compact on $L^2(\R^2)$ and
\[
 \sum_{n\le N}s_n(A)^2\lesssim D^2\|w\|_2^2\log(1+N).
\]
\end{lemma}
\begin{proof}
Cauchy--Schwarz in space bounds the absolute pairing by the integral with kernel $D|t-s|^{-1/2}$ acting on the two functions $\sqrt{w(s)}\|f(s,\cdot)\|_2$ and $\sqrt{w(t)}\|g(t,\cdot)\|_2$. Indeed, at fixed $s$,
\[
 \int W(s,y)|f(s,y)|\,dy\le\sqrt{w(s)}\|f(s,\cdot)\|_2.
\]
By H\"older in time with exponents $4$ and $2$, since $1/4+1/2=3/4$,
\[
 \big\|\sqrt w\,\|f(s,\cdot)\|_2\big\|_{L^{4/3}_s}
 \le\|\sqrt w\|_{L^4_s}\|f\|_{L^2_{s,y}}=\|w\|_2^{1/2}\|f\|_2.
\]
The analogous estimate for $g$ contributes the second factor $\|w\|_2^{1/2}$. The one-dimensional Hardy--Littlewood--Sobolev inequality thus gives, for time restriction $P_J$ to any interval $J$,
\begin{equation}\label{local}
 \|P_JAP_J\|_{\rm op}\lesssim D\|w\ind_J\|_2 .
\end{equation}

Assume $\|w\|_2>0$. Starting with $\R$, cut each interval into consecutive halves of equal $w^2dt$ mass. Such cuts exist by continuity of the indefinite integral. A plateau in that integral carries zero mass. At depth $j$ the $2^j$ intervals form a partition $\mathcal D_j$ up to endpoints. Set
\[
 D_j=\sum_{J\in\mathcal D_j}P_JAP_J,\qquad B_j=D_j-D_{j+1}.
\]
At depth zero $D_0=A$. At depth $j$, $\|w\ind_J\|_2^2=2^{-j}\|w\|_2^2$ on every cell. Inputs and outputs from different cells occupy disjoint time intervals. Applying \eqref{local} to each cell therefore gives
\begin{align*}
 \|D_j f\|_2^2
 &=\sum_{J\in\mathcal D_j}\|P_J A P_J f\|_2^2\\
 &\lesssim D^2 2^{-j}\|w\|_2^2\sum_{J\in\mathcal D_j}\|P_J f\|_2^2
 =D^2 2^{-j}\|w\|_2^2\|f\|_2^2 .
\end{align*}
Thus $\|D_j\|_{\rm op}\lesssim D\|w\|_2 2^{-j/2}$.

Each $B_j$ consists precisely of the two off-diagonal rectangles between the children $J_-,J_+$ of each $J$. If their cut is $c$, then
\begin{align*}
 \|P_{J_-}AP_{J_+}\|_{\mathfrak S^2}^2
 &\le D^2\int_{J_-}\int_{J_+}\frac{w(t)w(s)}{s-t}\,ds\,dt\\
 &\le \pi D^2\|w\ind_{J_-}\|_2\|w\ind_{J_+}\|_2 .
\end{align*}
Indeed the substitution $u=c-t$, $v=s-c$ gives the kernel $(u+v)^{-1}$ on the positive half-line. The Schur weight $u^{-1/2}$ works since
$\int_0^\infty v^{-1/2}(u+v)^{-1}\,dv=\pi u^{-1/2}$, by $v=uz^2$. The reverse rectangle has the same bound. Summing both directions and using $2ab\le a^2+b^2$ gives $\|B_j\|_{\mathfrak S^2}^2\le\pi D^2\|w\|_2^2$.

A pair of times can first fall into distinct children at only one depth. Hence the kernels of distinct $B_j$ have disjoint supports. Because $D_0=A$, telescoping gives $H_m=\sum_{j=0}^{m-1}(D_j-D_{j+1})=A-D_m$. The Hilbert--Schmidt inner product is the $L^2$ inner product of the kernels. Disjoint support therefore gives exact square summation, even though the ranges at distinct depths need not be orthogonal. In particular,
\[
 \|H_m\|_{\mathfrak S^2}^2\le m\pi D^2\|w\|_2^2 .
\]
Thus $A$ is the operator norm limit of compact operators. By the approximation characterization of singular values,
$s_n(A)\le s_n(H_m)+\|D_m\|_{\rm op}$. Squaring and summing gives a bound by $2\|H_m\|_{\mathfrak S^2}^2+2N\|D_m\|_{\rm op}^2$. Choose $m=\lceil\log_2(1+N)\rceil$.
\end{proof}

\begin{corollary}\label{sch}
For $2<q\le3$ we have $\|A\|_{\mathfrak S^q}\lesssim D\|w\|_2(q-2)^{-1/2}$.
\end{corollary}
\begin{proof}
Normalize the constant in the squared partial sum estimate to one by scaling $A$. Then $a_n=s_n^2$ is decreasing and its partial sums are bounded by those of $b_n=1/n$ since $\sum_{n\le N}1/n\ge\log(1+N)$. For $r=q/2>1$ the weights $a_n^{r-1}$ decrease. To see the weighted comparison explicitly, put $S_m=\sum_{n\le m}(b_n-a_n)\ge0$ and $u_n=a_n^{r-1}$. Substitution of $b_n-a_n=S_n-S_{n-1}$ with $S_0=0$ gives
\[
 \sum_{n=1}^N (b_n-a_n)u_n
 =S_Nu_N+\sum_{n=1}^{N-1}S_n(u_n-u_{n+1})\ge0 .
\]
Rearranging and applying H\"older with exponents $r$ and $r/(r-1)$ gives
\[
 \sum_{n\le N}a_n^r\le\sum_{n\le N}b_na_n^{r-1}
 \le\left(\sum_{n\le N}b_n^r\right)^{1/r}
       \left(\sum_{n\le N}a_n^r\right)^{1-1/r}.
\]
Cancel the last factor when nonzero. By integral comparison, $\sum_{n\ge1}n^{-r}\le1+(r-1)^{-1}=1+2/(q-2)$. Since $0<q-2\le1$ and $1/q<1/2$, taking the $q$th root gives
\[
 \left(1+\frac{2}{q-2}\right)^{1/q}
 \le 3^{1/q}(q-2)^{-1/q}\le\sqrt3\,(q-2)^{-1/2}.
\]
Restoring the scale proves the bound.
\end{proof}

\section{Dual testing for the evolution}
It suffices to take $\lambda_j\ge0$ by pointwise domination. Let $V\ge0$ be bounded of compact support, $W=\sqrt V$, and $Lf=WU(t)f$. Unitarity and the finite time support give boundedness. In the unitary Fourier convention the kernel of $LL^*$ is
\[
 W(t,x)(4\pi i(t-s))^{-1/2}\exp\left(\frac{i(x-y)^2}{4(t-s)}\right)W(s,y).
\]
To verify the identity, insert the Fourier multiplier $e^{-\delta\xi^2}$ between $L$ and $L^*$. The Gaussian integral replaces $i(t-s)$ by $\delta+i(t-s)$ in the heat kernel. Its modulus is bounded by $(4\pi|t-s|)^{-1/2}$. The absolute pairing estimate in Lemma~\ref{prefix} permits dominated convergence, while the regularizing multiplier converges strongly to the identity.

Thus \eqref{kernel} holds with $D=(4\pi)^{-1/2}$ and $\|w\|_2=\|V\|_{L^2_tL^1_x}$. The positive compact operators $L^*L$ and $LL^*$ have the same nonzero eigenvalues. Write $d_j=\langle L^*Lf_j,f_j\rangle$. For $q\ge2$ Jensen's inequality in an eigenbasis gives
\[
 \sum_{j=1}^N d_j^q\le\sum_{j=1}^N\langle (L^*L)^q f_j,f_j\rangle
 \le\sum_{n=1}^N s_n(LL^*)^q.
\]
For the second inequality take orthonormal eigenvectors $e_n$ for the positive eigenvalues $\mu_n$ in decreasing order. In Jensen's inequality the missing mass in the kernel of $L^*L$ is assigned eigenvalue zero. On summing over $j$, the weight of $\mu_n^q$ is $a_n=\sum_{j\le N}|\langle f_j,e_n\rangle|^2$. Bessel's inequality first in $j$ and then in $n$ gives $a_n\le1$ and $\sum_n a_n\le N$. Extending the eigenvalue list by zeros if necessary, we obtain
\[
 \sum_{n>N}a_n\mu_n^q
 \le\mu_N^q\sum_{n>N}a_n
 \le\mu_N^q\sum_{n\le N}(1-a_n)
 \le\sum_{n\le N}(1-a_n)\mu_n^q .
\]
Adding $\sum_{n\le N}a_n\mu_n^q$ proves the asserted bound.

Now the pairing of the density in \eqref{ineq} with $V$ equals $\sum_j\lambda_jd_j$. Use sequence H\"older with $q=\beta/(\beta-1)$ and Lemma~\ref{prefix} at $q=2$ or Corollary~\ref{sch} at $q>2$. The first bound works for all $\beta\le2$ because $\|\lambda\|_2\le\|\lambda\|_\beta$.

It remains to justify recovery of the mixed norm using bounded compactly supported tests. Denote the nonnegative density by $\rho$. H\"older immediately gives $\int V\rho\le\|V\|_{L^2_tL^1_x}\|\rho\|_{L^2_tL^\infty_x}$. For the converse fix $R>0$, put $\rho_R=\min(\rho,R)\ind_{[-R,R]^2}$ and let $m(t)=\operatorname{ess\,sup}_x\rho_R(t,x)$. This function is measurable since for each $a\ge0$ the condition $m(t)>a$ is equivalent to $|\{x:\rho_R(t,x)>a\}|>0$.

Suppose $\|m\|_2>0$. For $0<\eps<1$ and $m(t)>0$ define
\[
 E_t=\{x:\rho_R(t,x)>(1-\eps)m(t)\},\qquad
 V(t,x)=\frac{m(t)}{\|m\|_2}\frac{\ind_{E_t}(x)}{|E_t|}.
\]
Set $V=0$ on the remaining sections. Each relevant $E_t$ has positive finite measure, and $t\mapsto |E_t|$ is measurable by Tonelli. Hence $\|V\|_{L^2_tL^1_x}=1$ and
\[
 \int V\rho_R\ge \frac{1-\eps}{\|m\|_2}\int m(t)^2\,dt=(1-\eps)\|m\|_2 .
\]
Although $V$ may be unbounded, $\min(V,K)$ is an admissible test of norm at most one. Pass to the limit $K\to\infty$ by monotone convergence, then let $\eps\downarrow0$. The case $\|m\|_2=0$ needs no test. As $R$ increases to infinity through the integers, the spatial essential suprema increase to that of $\rho$ almost everywhere, so another application of monotone convergence proves the mixed norm identity. Since $q-2=(2-\beta)/(\beta-1)$ this proves the claimed upper bounds.

\section{Disjoint energy intervals}
For $j=1,\ldots,N$ take $I_j=[\sqrt{2j},\sqrt{2j+1}]$ and $\wh f_j=|I_j|^{-1/2}\ind_{I_j}$ with unitary Fourier transform. These data are orthonormal. For $0\le t\le1$,
\[
 |U(t)f_j(0)|\ge\frac1{\sqrt{2\pi|I_j|}}
 \int_{I_j}\cos(t(\xi^2-2j))\,d\xi
 \ge\frac{\cos(1)}{\sqrt{2\pi}}\sqrt{|I_j|}.
\]
We have factored out a common phase. The outputs are continuous in space, so evaluation at zero is bounded by the essential supremum. Rationalizing the endpoints gives
\[
 |I_j|=\frac{1}{\sqrt{2j+1}+\sqrt{2j}}\asymp j^{-1/2}.
\]
For nonnegative coefficients, summing the squared pointwise bounds and integrating the constant lower bound on the time interval of length one gives
$\|\sum_j\lambda_j|U(t)f_j|^2\|_{L^2_tL^\infty_x}\gtrsim\sum_j\lambda_j j^{-1/2}$. Consequently \eqref{ineq} implies
\[
 C_{\beta,N}\gtrsim\sup_{\lambda\ge0,\ \|\lambda\|_\beta=1}\sum_{j\le N}\lambda_j j^{-1/2}
 =\left(\sum_{j\le N}j^{-q/2}\right)^{1/q}.
\]
For $q=2$ this gives the endpoint lower bound. For $q>2$ put $h=(q-2)/2$. Since $x^{-1-h}$ decreases,
\[
 \sum_{j=1}^N j^{-q/2}\ge\int_1^{N+1}x^{-1-h}\,dx
 =\frac{1-e^{-h\log(N+1)}}h.
\]
For $0\le z\le1$, concavity gives $1-e^{-z}\ge(1-e^{-1})z$, while for $z\ge1$ monotonicity gives $1-e^{-z}\ge1-e^{-1}$. Thus the sum is at least $(1-e^{-1})M$ with $M=\min(\log(N+1),1/h)$. Finally $M^{1/q}/M^{1/2}=M^{-h/q}\ge h^{h/q}$ is bounded below on $0<h\le1/2$. This proves Theorem~\ref{main}.

\Needspace{5\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/critical-growth-in-orthonormal-strichartz-estimates-on-the-line}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
OpenAI Codex assisted with mathematical reasoning, literature searches, drafting and typesetting. The authors are responsible for the statements, proofs and references in this manuscript.

\end{document}